\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=26mm,bottom=27mm]{geometry}
\usepackage{xcolor,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Asymptotic expansions for the moments of shifted-prime divisors},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\e}{\mathrm e}
\newcommand{\ph}{\varphi}
\newcommand{\E}{\mathbb E}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cH}{\mathcal H}
\newcommand{\cT}{\mathcal T}
\newcommand{\cB}{\mathcal B}
\newcommand{\bE}{\mathbf E}
\newcommand{\sft}{\mathbf s}
\newcommand{\ssg}{\mathfrak S}

\newcommand{\eS}{\mathbf e}
\newcommand{\piv}{\mathcal U}
\newcommand{\pp}{\mathbb P}
\makeatletter
\renewcommand*\l@section{\vskip4.4pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries Asymptotic expansions for the moments\\[3pt]
of shifted-prime divisors\par}
\vspace{12pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}

\begin{abstract}
Let $\omega^*(n)$ count the divisors of $n$ of the form $p-1$
with $p$ prime. For each fixed integer $k\ge2$ we obtain
\[
  \frac1x\sum_{n\le x}\omega^*(n)^k
    =(\log x)^{2^k-k-1}
      \left(\sum_{0\le j<k/2}\frac{C_{k,j}}{(\log x)^j}
           + O_{k,\eps}\big((\log x)^{-k/2+\eps}\big)\right).
\]
We give the corresponding expansion for the number of ordered
tuples of $k$ primes for which the least common multiple of
the $p_i-1$ is at most $x$. The leading terms establish two
asymptotics conjectured by Fan and Pomerance with the constants obtained
by Ding and Fan under the Elliott--Halberstam conjecture.
In place of this hypothesis we use a recent estimate
of Hughes for primes with specified factors in a shift.
For the leading terms alone we also give a short deduction
from work of Karalis and Cleveland. Both inputs are preprints.

The second coefficient in each expansion is positive for
$k\ge3$. At $k=2$ we obtain
$\zeta(2)^2\zeta(3)\log x/\zeta(6)+O_\eps((\log x)^\eps)$
for the mean square. We leave open the size of the remainder
at this order.

The expansions hold for mixed moments with any fixed nonzero
integer shifts. They also allow observations of the small
prime factors and the relative sizes of the divisors.
We expand the discrepancies in all prime conditions before
choosing the variables on which to apply Hughes's theorem.
This permits us to keep the small coordinates of the least
common multiple, whose contribution enters the second term.
For related systems of shifted monomials we give estimates
for prime values and cancellation of Liouville and
M\"obius signs, including products indexed by the edges of
a forest.
\end{abstract}
\tableofcontents
\clearpage
\section{Two counts with the same leading constant}\label{sec:results}

How often does an integer $n$ have several divisors $b$ for
which $b+1$ is prime? For a given list $b_1,\ldots,b_k$ the
exact number of such multiples $n\le x$ is
$\lfloor x/[b_1,\ldots,b_k]\rfloor$, where brackets denote
the least common multiple. There are two natural counts.
One can count a list once, when it has at least one multiple,
or once for every multiple. Their leading terms determine each
other in one direction by partial summation. Already for the
next term, the integer part in this relation matters.

We allow different shifts. Let $k\ge2$ be a fixed integer,
let $\sft=(s_1,\ldots,s_k)$ be a tuple of fixed nonzero
integers, and put
\[
  \omega^*_s(n)=\#\{b\mid n:b+s\ \text{is prime}\},\qquad
  P_i(b)=\ind_{b+s_i\ \text{is prime}} .
\]
Divisors and primes are positive. All tuples are ordered,
with repetitions allowed. We study
\begin{align}
  P_\sft(x)&=\sum_{[b_1,\ldots,b_k]\le x}\prod_{i=1}^k P_i(b_i),
       \label{eq:count}\\
  M_\sft(x)&=\frac1x\sum_{n\le x}\prod_{i=1}^k\omega^*_{s_i}(n)
       =\frac1x\sum_{h\le x}P_\sft(x/h).                    \label{eq:floor}
\end{align}
Throughout, $L=\log x$, $\ell=\log L$, $d=2^k-k-1$ and
$m=\lceil k/2\rceil$. Implied constants may depend on $k$,
the shifts and any indicated fixed parameters.

\begin{thm}\label{th:counts}
For every $\eps>0$, as $x\to\infty$,
\begin{align}
 P_\sft(x)&=xL^{d-1}
 \left(\sum_{j=0}^{m-1}\frac{B_j(\sft)}{L^j}
              +O_\eps(L^{-k/2+\eps})\right),\label{eq:p}\\
 M_\sft(x)&=L^d
 \left(\sum_{j=0}^{m-1}\frac{C_j(\sft)}{L^j}
              +O_\eps(L^{-k/2+\eps})\right).\label{eq:m}
\end{align}
The constants are given by \eqref{eq:formula} below.
In particular,
\[
       B_0(\sft)=dC_0(\sft)>0,\qquad
       B_1(\sft),\ C_1(\sft)>0\quad(k\ge3).
\]
\end{thm}

For a direct expression for the leading terms write
$[k]=\{1,\ldots,k\}$, $h_p=\#\{i:p\nmid s_i\}$ and
$\alpha_p=(p-2)/(p-1)$. We use $0^0=1$. Then
\begin{align}
 \cA_\sft
   &=\prod_p\left\{(1-1/p)^{d+1}
                   \sum_{v\ge0}\frac{(v+\alpha_p)^{h_p}}{p^v}\right\},
                   \label{eq:prod}\\
 C_0(\sft)
   &=\frac{\cA_\sft}{d!}
       \int_{[0,\infty)^k}
           \prod_{\varnothing\ne S\subseteq[k]}
            \left(1+\sum_{i\in S}u_i\right)^{-1}
                  \dd u_1\cdots\dd u_k.                    \label{eq:leading}
\end{align}
All products indexed by $p$ run over primes.
In particular, permuting the shifts, changing their signs or replacing any
shift by another with the same prime divisors leaves all
the coefficients unchanged, as the local formula will show. The positivity of the second term takes more work.
The correction from the outer boundary is negative, and the
contributions of individual primes to individual coordinates
can have either sign. We group the local corrections by
divisor in Section~\ref{sec:sign}.

\subsect{Divisors of the form $p-1$}
For $\sft=(1,\ldots,1)$, Fan and Pomerance
\cite[before Theorem~4]{FP} conjectured both leading
asymptotics in Theorem~\ref{th:counts}. The formulae
\eqref{eq:prod}--\eqref{eq:leading} in this case are those of
Ding and Fan \cite[(3)--(5)]{DF}, who obtain the two
asymptotics assuming the Elliott--Halberstam conjecture
for the residue $1$. Our proof uses a theorem of Hughes
\cite[Theorem~36]{Hughes} in place of a conjecture on the
distribution of primes in progressions. This is a recent
preprint. For the leading terms alone, Section~\ref{sec:history}
gives a shorter argument using another preprint.

For $k=2$ one gets
\begin{equation}\label{eq:c2}
 C_0(1,1)=\zeta(2)\prod_p\left(1+\frac1{p(p-1)}\right)
         =\frac{\zeta(2)^2\zeta(3)}{\zeta(6)}
         =3.19708799\ldots
\end{equation}
as conjectured by K.~S.~Fan \cite[Conjecture~4.1]{Fan}.
Indeed the local sum in \eqref{eq:prod} gives the displayed
factor by two differentiations of a geometric series.
In \eqref{eq:leading}, integrating in $u_2$ leaves
$\int_0^\infty \log(1+u)/(u(1+u))\dd u=\zeta(2)$.
Hence
\[
 M_{(1,1)}(x)= C_0(1,1)L+O_\eps(L^\eps).
\]
Murty and Murty \cite[(1.3)]{MM} ask for a bounded error.
The numerical suggestion in the chapter version of the work
of Fan and Pomerance \cite[\S1.2]{FPchapter} is instead
$C_0(1,1)(L-\ell)+O(1)$. See also the computations in
\cite[Appendix~A.2]{BBmore}. Our error admits both possibilities.
Section~\ref{sec:sign} explains why the sign argument starts
at $k=3$.

\subsect{Where the saving comes from}
For two divisors write $b_1=ac$, $b_2=bc$, $(a,b)=1$.
The common multiple condition is $abc\le x$. Suppose that
each prime indicator is written as a model weight plus an
error. In the term with two errors we seek cancellation in
$a$ or in $b$. With just the first error we can also use
$c$, since the model for $bc+s_2$ is stable under specified
changes to the large prime factors of $c$. Thus every term
with an error gives us at least two variables to try. Bounds
by absolute values are needed only when both variables have
too few prime factors in the available ranges.

For $k$ divisors the corresponding number of variables is
at least $k$. Each gives nearly half a power of its own
logarithm. We must add these savings over sizes all the
way down to $1$, allowing for the logarithmic denominators
in the prime densities. The resulting comparison keeps a
discrete sum. Passing to an integral in the interior alone
would lose the terms contributed by small divisors of the
least common multiple. We compute them by integrating on
faces of a simplex.

\section{Earlier work and a shorter proof of the leading terms}\label{sec:history}

\subsect{The integer average}
Murty and Murty \cite[Theorems~1.1 and 1.2]{MM}
proved an upper bound of order $L$ for the mean square,
and a lower bound of order $\ell^3$. For the matching lower
bound see Ding \cite{Ding} with the correction by Fan and
Pomerance \cite[\S7]{FP}. The latter authors proved the
order of magnitude of the third moment. Gabdullin
\cite[Theorem~1.1 and (2.1)]{Gab} obtained the predicted
orders of magnitude for all integral $k\ge2$ in both
problems. We use his coordinates for the least common
multiple. Bansemer and Breyer \cite[Theorem~1.9]{BBmore}
obtained both leading terms for $k=2$ with relative error
$O_\eps(L^{-1/2+\eps})$ under their bilinear hypothesis
$\mathrm{T1}(1)$.

There is an important distinction between two summation
domains in this problem. By \eqref{eq:floor} and
$P_{(1,1)}(x)\ll x$, the mean square agrees up to $O(1)$
with the sum of $1/[p-1,q-1]$ over $[p-1,q-1]\le x$.
Extending to the square $p,q\le x$ adds $\gg L$ by
\cite[Theorem~5]{FP}, apart from a possible endpoint
$p=x+1$ or $q=x+1$ costing $O(1)$. In Ding, Guo and Zhang
\cite[Lemma~2.4]{DGZ}, expanding the square and using
$\sum_{m\mid n}\ph(m)=n$ gives precisely this enlarged
domain. This accounts for the difficulty with the different
constant in their Theorem~1.1. See also
\cite[\S11.4]{BBmore}. For all $k$ we
implement the integer part in \eqref{eq:floor} by adjoining
a single unrestricted variable.

\subsect{The argument of Ding and Fan}
For the two leading terms with all shifts equal to $1$ one
can retain the proof of Ding and Fan \cite[Theorem~1]{DF}
with a change in their \S4.1. We give the details to
specify exactly how much distribution in arithmetic
progressions suffices. They use a fixed-class version of
the conjecture of Elliott and Halberstam \cite{EH} with
arbitrary logarithmic savings. A much smaller relative
saving for almost all moduli suffices if we retain the
other prime densities during each replacement.

Use the notation of \cite[\S4.1]{DF} in this paragraph.
There are $N_0=2^k-1$ positive variables $a_S$ indexed by
nonempty subsets of $[k]$, with $b_i=\prod_{S\ni i}a_S$.
The interior boxes have sides $[A_S,(1+\eta)A_S)$,
$A_S\ge x^\delta$ and $\prod_S A_S\le x$, for fixed
$0<\delta<1/N_0$, $0<\eta<1$. Write $V$ for the volume.
The initial restrictions are $d_S\mid a_S$, where each
$d_S$ divides the product of primes up to a fixed $z$.
Write $A_i=A_{\{i\}}$, $d_i=d_{\{i\}}$ and put
\[
  Q_i=\prod_{\substack{S\ni i\\|S|\ge2}}a_S,\qquad
  M_i=\prod_{\substack{S\ni i\\|S|\ge2}}A_S,\qquad X_i=A_i M_i .
\]
When the shared coordinates are fixed, the $k$ counts in
the singleton coordinates are independent. In each one
the required replacement is \cite[(23)]{DF},
\[
  \#\{A_i\le u<(1+\eta)A_i:d_i\mid u,\ Q_i u+1\text{ prime}\}
  \quad\longrightarrow\quad
  \frac{Q_i}{\ph(d_iQ_i)}
       \int_{A_i}^{(1+\eta)A_i}\frac{\dd u}{\log(1+Q_i u)} .
\]

For $Q\asymp_k M_i$ we have $d_i Q\le X_i^{1-\delta/2}$
for large $x$. Apply Karalis and Cleveland
\cite[Theorem~1.1(a), version~2]{KC} in the class $1$ with
parameter $\min(1/8,\delta/3)$ on a grid of mesh $X_i/L$
covering $[X_i,c_k X_i]$ for a sufficiently large $c_k$.
The moduli lie in a bounded number of dyadic intervals.
For each fixed $A>0$, outside $O_A(M_i L^{-A})$ values
of $Q$ we obtain
\[
 \sup_{X_i\le t\le c_k X_i}
 \abs{\pi(t;d_iQ,1)-\frac{\operatorname{li}(t)}{\ph(d_iQ)}}
      \ll \frac{A_i\ell}{L^{1+3/8}} .
\]
Here and in this argument constants may also depend on
$\delta,\eta,z$. Indeed, take exceptional exponent $A+2$
in that theorem. Use the prime number theorem,
$Q/\ph(Q)\ll\ell$, $\log X_i\asymp L$ and monotonicity
between adjacent grid points. Left limits cost at most one.
On every $Q$ the count and the replacement are
$O(A_i\ell/L)$ by Brun--Titchmarsh
\cite[Theorem~4.2]{Sieve} and $\log A_i\gg L$.

Let $\tau_a$ be the ordered $a$-fold divisor function,
and let $\rho=2^{k-1}-1$. The number of representations
of $Q$ in the shared coordinates containing $i$ is at
most $\tau_\rho(Q)$. By Cauchy's inequality and
$\tau_\rho^2\le\tau_{\rho^2}$, the sum of this multiplicity
over the exceptional $Q$ is $O_A(M_i L^{(\rho^2-1-A)/2})$.
On the other $Q$ count the choices directly, in $O(M_i)$.
Taking $A>\rho^2+2$ and telescoping the product, we get
an error $O(V\ell^k L^{-k-3/8})$ for all $k$ replacements
in one box. This is $o(V/\prod_i\log X_i)$ uniformly.
It gives \cite[(25)]{DF} after their \S4.2, with no need
for the full strength of their (24). The volumes sum to
$O(xL^{N_0-1})$. Their Lemma~3 and \S\S4.3--4.4 treat the
boundary, large primes and integration without any further
use of the conjecture. This proves their (6), and their
(7) follows by partial summation.

\subsect{Keeping more terms}
We now give a separate proof of Theorem~\ref{th:counts}.
The recent work of Yuchen Fan \cite[Theorems~1 and 2]{YFan}
addresses a related average over shifted primes, including
real moments. The comparison in \cite[\S5]{YFan} uses
Hughes's theorem with weights that depend on the small
prime factors of several variables. We will need this
freedom even for the unweighted problem. A model for one
prime condition becomes a weight in the comparison for
another. We expand all the errors first, which determines
precisely which variables remain available for averaging.
The discrete model can then be integrated with a separate
correction for each small coordinate.

A related precedent for the length of the expansion is
Hughes's result \cite[Corollary~6]{Hughes} on the average
of $\tau_k$ at a shift of a prime. It also recovers
$\lceil k/2\rceil$ coefficients. Here a separate
difficulty comes from the interaction of $k$ prime
conditions and the singularities of their densities.
Section~\ref{sec:systems} gives applications of the
comparison alone. The reader interested in the
coefficients can go directly from Section~\ref{sec:sieve}
to Section~\ref{sec:faces}.

\section{The local factors and the joint expansion}\label{sec:local}

\subsect{Coordinates}
Use one of the two collections
\[
  \cC=\{S\subseteq[k]:S\ne\varnothing\}
  \qquad\text{or}\qquad
  \cC=\{S\subseteq[k]\}.
\]
Put $N=|\cC|$, $r=N-k-1$ and $\rho=2^{k-1}-1$. Thus
$r=d-1$ or $d$, respectively, and $m\le\rho$.
Consider positive integers $a_S$ with
\begin{equation}\label{eq:chain}
 (a_S,a_T)=1\quad\text{if neither } S\subseteq T
        \text{ nor }T\subseteq S,\qquad
 b_i=\prod_{S\ni i}a_S.
\end{equation}
We call the indices $i$ rows, and the indices $S$ coordinates.
The values $b_i$ determine all the nonempty coordinates.
At each prime $p$, the exponents $e_i=v_p(b_i)$ give
\begin{equation}\label{eq:reconstruct}
 v_p(a_S)=\#\{j\ge1:\{i:e_i\ge j\}=S\}\qquad(S\ne\varnothing).
\end{equation}
Indeed, the sets with positive exponent form a chain
under inclusion. Listing them in decreasing order, each
with its multiplicity, gives the sets in
\eqref{eq:reconstruct}, because $i$ occurs in precisely
the first $e_i$ positions. Conversely the construction
gives \eqref{eq:chain}. Thus
\[
                   [b_1,\ldots,b_k]=\prod_{S\ne\varnothing}a_S .
\]
This is the decomposition in \cite[(2.6)--(2.7)]{Gab}
and \cite[(9)--(11)]{DF}. When present, $a_\varnothing$
is the variable $h$ of \eqref{eq:floor}. In both cases
the domain is \eqref{eq:chain} with $\prod_{S\in\cC}a_S\le x$.
We use $\sum^*$ for this sum.

\subsect{Sizes and prime exponents}
Write $|t|=\sum_S t_S$ on the positive orthant, and set
\[
  t_S=\frac{\log a_S}{L},\qquad g_i(t)=\sum_{S\ni i}t_S,
  \qquad
  E=(v_p(a_S))_{p\le Z,\,S\in\cC},\qquad H=1+\log Z .
\]
Let $\cT=\{t\ge0:|t|\le1\}$, $\cH=\{t\ge0:|t|=1\}$.
On $\cH$ we use Lebesgue measure in all but one coordinate,
eliminating the remaining one by the sum condition. The
mass of $\cH$ is $1/(N-1)!$.

Here is the candidate limiting law $\bE$ for $E$.
Independently at each $p\le Z$, draw $e\in\mathbb N_0^k$
with probability proportional to
\begin{equation}\label{eq:ep}
 (1-1/p)^d\, p^{-\max_i e_i}\prod_{i=1}^k c_{p,i}(e_i),\qquad
 c_{p,i}(e)=
 \begin{cases}
  \ind_{e=0} & p\mid s_i,\\
  \alpha_p & p\nmid s_i,\ e=0,\\
  1 & p\nmid s_i,\ e>0 .
 \end{cases}
\end{equation}
Apply \eqref{eq:reconstruct}. When $\varnothing\in\cC$,
add an independent exponent with probability
$(1-1/p)p^{-v}$ at $v\ge0$ for that coordinate.
The normalizing mass in \eqref{eq:ep} is
\begin{equation}\label{eq:local}
 A_p=(1-1/p)^{d+1}\sum_{v\ge0}p^{-v}(v+\alpha_p)^{h_p}.
\end{equation}
To see this, write $p^{-\max e_i}=(1-1/p)
\sum_{v\ge\max e_i}p^{-v}$ and sum separately over
$0\le e_i\le v$. In particular $A_p>0$, including
when $p=2$. For $p\nmid\prod_i s_i$, the terms $v=0,1$
give $1+(2^k-k)/p+O_k(p^{-2})$ before multiplication
by $(1-1/p)^{d+1}$, and the remaining terms are
$O_k(p^{-2})$. This proves absolute convergence and
positivity in \eqref{eq:prod}.

\begin{thm}\label{th:joint}
Let $1\le Z\le\exp(\sqrt L)$. For every $E$ let
$\Phi(\cdot,E)$ be $C^m$ on $\cT$, with all partial
derivatives of orders $0$ to $m$ bounded in modulus by
one, uniformly in $E$. We take derivatives up to the
boundary by continuity. Then
\begin{equation}\label{eq:joint}
 \frac1{x L^r}\sum{}^*\Phi(t,E)\prod_iP_i(b_i)
   =\sum_{j=0}^{m-1}\frac{c_j(\Phi,Z)}{L^j}
            +O_\eps\left(L^\eps(H/\sqrt L)^k\right).
\end{equation}
The coefficients \eqref{eq:formula} satisfy
$|c_j(\Phi,Z)|\ll H^j$, and
\begin{equation}\label{eq:law}
 c_0(\Phi,Z)=\cA_\sft
     \int_{\cH}\frac{\E\Phi(\omega,\bE)}
                         {\prod_i g_i(\omega)}\dd\omega .
\end{equation}
\end{thm}

For example, one may take $\Phi$ to be the indicator of
any set of valuation vectors. On dividing by the unweighted count, which
has a positive leading constant by Lemma~\ref{lem:face}
and \eqref{eq:law} with $Z=1$, the probability differs from the model
probability by $O_\eps(L^\eps(H/\sqrt L)^k+H/L)$,
uniformly over the event. In particular this gives convergence
in total variation up to $Z=\exp(L^{1/2-\sigma})$ for each
fixed $0<\sigma<1/2$. Smooth dependence on the sizes is
needed for the higher coefficients. A first-order estimate
for Lipschitz tests is given after the proof.

\subsect{Recovering the two counts}
Take $\Phi=1$, $Z=1$. The sum in \eqref{eq:joint} before
normalization is $P_\sft(x)$ or $xM_\sft(x)$, according
as the empty set is absent or present. Let
$I=\int_{\cH}\prod_i g_i(\omega)^{-1}\dd\omega$.
In the integral
\[
       \int_{[0,\infty)^N}\e^{-|t|}
                   \prod_i g_i(t)^{-1}\dd t
\]
integration in the radial coordinate $|t|$ gives $r!I$.
On the other hand, substituting
$1/g_i(t)=\int_0^\infty\exp(-u_i g_i(t))\dd u_i$ gives
the integral in \eqref{eq:leading} by Tonelli's theorem.
The empty coordinate, if present, integrates to one.
Finiteness follows from Lemma~\ref{lem:face} below.
This proves \eqref{eq:leading} and the relation
$B_0=dC_0$ once \eqref{eq:joint} is known.

\section{Expanding the prime conditions}\label{sec:comp}

For $s\ne0$, $b\ge1$ put
\[
  \sigma_{p,s}(b)=
  \begin{cases}
    0 & p\mid b,\ p\mid s,\\
    p/(p-1) & p\text{ divides exactly one of }b,s,\\
    1-1/(p-1)^2 & p\nmid bs,
  \end{cases}
  \qquad
  \ssg_s(b)=\prod_p \sigma_{p,s}(b).
\]
The factor is the mean of $(1-1/p)^{-1}\ind_{p\nmid bU+s}$
over units $U$ modulo $p$. We use the weights
\[
 W_i(b)=\frac{\ssg_{s_i}(b)}{\max(1,\log b)},\qquad
 D_i(b)=P_i(b)-W_i(b).
\]
The cutoff at $1$ in the denominator permits every positive
$b$. The behavior of $W_i$ at bounded $b$ will have no
effect on the coefficients we compute.

\begin{prop}\label{prop:comp}
Let $\Phi$ be bounded in modulus by one and $1$-Lipschitz
in the size variables for the sum norm, with arbitrary
dependence on $E$. In the range of Theorem~\ref{th:joint},
\begin{equation}\label{eq:comp}
 \sum{}^*\Phi(t,E)\left(\prod_i P_i(b_i)-\prod_i W_i(b_i)\right)
         \ll_\eps x L^{r+\eps}(H/\sqrt L)^k .
\end{equation}
\end{prop}

Expand the difference into products with $D_i$ on
$i\in J$ and $W_i$ elsewhere, where $\varnothing\ne J\subseteq[k]$.
For this term we can use any coordinate in
\[
         \piv(J)=\{S\in\cC:|S\cap J|=1\},\qquad
         |\piv(J)|=|J|\,2^{k-|J|}\ge k .
\]
In fact, if $S\cap J=\{i\}$, all other discrepancies are
independent of $a_S$. For the model weights involving $a_S$
we can retain a short list of valuations and a smooth
dependence on $\log a_S$. We explain the comparison for such
a coordinate before estimating the tuples for which none
is available.

\subsect{Dyadic boxes and prime factors}
Take $A_S\le a_S<2A_S$ with $A_S$ powers of two and
$\prod_S A_S\le x$. Write
\[
 h_S=1+\log A_S,\qquad h'_i=\sum_{S\ni i}h_S,\qquad
 V=\prod_S A_S .
\]
Fix a small $\beta>0$ and $0<\theta<1/2$. We choose
$\theta$ close to $1/2$ at the end. Use parameters $B,C,K$
as in Lemma~\ref{lem:marked} below, and put $z=L^B$,
$R=\max(z,Z)$. For a side $A$ put $h=1+\log A$.
If $h<L^\beta$, take no intervals. Otherwise use the list
\begin{equation}\label{eq:marks}
 \begin{gathered}
     \lambda_j=2^j C\ell,\qquad
     \cB_j=\{p:\exp\lambda_j<p\le\exp(2\lambda_j)\},\\
     j\ge0,\qquad \lambda_j\ge\log R,\qquad
             2\lambda_j\le U=h^\theta/64 .
 \end{gathered}
\end{equation}
An integer $u$ hits $j$ if some $p\in\cB_j$ divides $u$.
Call $u$ marked for this side if it hits at least $4K$
indices. The terminology follows \cite{KC}. Here the
intervals are chosen afresh for each side.

\begin{lem}\label{lem:marked}
Fix $\beta,\theta$ as above, a finite set of nonzero shifts,
a constant $C_0\ge2$ and $D>0$. We can choose an integer $K\ge1$ and then
$B,C$ sufficiently large in that order, with
$C>2B$, so that the following holds for each shift $s$ in the set.
Let $A,M\ge1$, $X_0=AM\le x$, $h\ge L^\beta$.
For $u\ge1$ set $E_R(u)=(v_p(u))_{p\le R}$.
With $D_s^*(b)=\ind_{b+s\ {\rm prime}}-
\ssg_s(b)/\max(1,\log b)$ we have
\begin{equation}\label{eq:marked}
 \sum_{M\le q\le C_0M}
 \sup_{I,F}\left|
 \sum_{\substack{u\in I\\u\ {\rm marked}}}
 D_s^*(qu)F(E_R(u))\right|\ll X_0 L^{-D}.
\end{equation}
Here $I$ is any subinterval of $[A,2A)$, and $F$ is any
function of modulus at most one. The bound also holds when
$D_s^*(qu)$ is replaced by $\lambda(qu+s)$ or
$\mu(qu+s)$, with $\lambda$ the Liouville function
and $\mu$ the M\"obius function. Choices inside the supremum
can depend on $q$.
\end{lem}

\subsect{Using the first marked coordinate}
Fix the box and choose the first marked coordinate of
$\piv(J)$ in a fixed order, if one exists. Suppose it is
$S$, with $S\cap J=\{i\}$. This decision imposes individual
restrictions on earlier coordinates. We claim a bound of
$O_T(V L^{-T})$ for its contribution for any prescribed
$T>0$, by choosing the parameters accordingly.

Put $u=a_S$, $A=A_S$, $b_i=qu$,
$M=\prod_{T'\ni i,\,T'\ne S}A_{T'}$. Thus
$M\le q\le 2^N M$. On the whole box all singular series
are $O(\ell)$, by the bound
$n/\ph(n)\ll 1+\log\log(3n)$ applied to $n=|bs|$.
In the model weights outside $D_i$, truncate their products
at $z$. This costs $O(V\ell^k L/z)$, since the omitted
primes dividing an argument have reciprocal sum $O(L/z)$
and the other changes sum to $O(1/z)$. Take $z$ larger
than all $|s_i|$. Impose the coprimalities in \eqref{eq:chain}
only up to $R$. For two coordinates the count of tuples
in the box where $p$ divides both is $O(V/p^2)$, as the
number of multiples on each side is zero or $O(A_{T'}/p)$.
Thus this costs $O(V\ell^k/R)$. These replacements are
made only in the part with a selected coordinate.

Fix the coordinates other than $u$. Its product cutoff
is an interval beginning at $A$ whenever nonempty,
independent of the observed valuations of $u$. Outside $D_i(qu)$ all dependence on $u$
is now through $E_R(u)$, marking, and the smooth or
Lipschitz factors
\[
      \Phi(t,E),\qquad \frac1{\max(1,\log b_l)}
                    \quad(l\in S\setminus\{i\}).
\]
For each value of $E_R(u)$ the product of these factors is
$O_k(1)$-Lipschitz in $\log u$. Lemma~\ref{lem:marked}
applies with this extra dependence at a bounded cost.
Indeed, express the product as its left endpoint value
plus the integral of its derivative in $\log u$ over an
interval of length at most $\log 2$. At each integration
point the derivative is a bounded function of $E_R(u)$
and the interval for $u$ is shortened. The finitely many
valuation vectors occurring on the side suffice here.

Denote the supremum in \eqref{eq:marked} by $T(q)$.
The coordinates outside row $i$ cost $O(V/X_0)$ choices.
For a fixed $q$ there are at most $\tau_N(q)$ choices
inside row $i$ apart from $u$. Since $T(q)\ll A\ell$,
\begin{align*}
 \sum_{M\le q\le 2^N M}\tau_N(q)T(q)
    &\ll \left(M L^{N^2-1}\right)^{1/2}
          \left(A\ell X_0 L^{-D}\right)^{1/2}.
\end{align*}
This absorbs the remaining factors of size $O(\ell^k)$
and proves the claim upon choosing $D>2T+N^2+5$ and
$B>T+3$. There are $O(L^N)$ boxes. It remains to
prove the lemma and then bound the terms for which
every coordinate of $\piv(J)$ is unmarked.

\section{Comparison in one coordinate}\label{sec:marks}

\subsect{The input}
Put $\Lambda_z(n)=\prod_{p\le z}(1-1/p)^{-1}
\ind_{(n,\prod_{p\le z}p)=1}$ for positive integers $n$.
We use the following estimate of Hughes
\cite[Theorems~12 and 36, \S2]{Hughes} with band width
parameter $2$ and shift $-s$. Fix
\[
  0<\theta<1/2,\qquad
  0<\kappa<\min(\theta,(1-2\theta)/3),\qquad D'>0.
\]
There are an integer $K\ge1$ and constants $B_*,C_*>0$
with the following property. For large $Y$ put $L_Y=\log Y$.
Take $C_*\log L_Y\le w\le L_Y^\kappa$ and form the list
$w,16w,16^2w,\ldots$ up to $L_Y^\theta/2$. Choose any
$K$ entries and let $\cA$ be the set of products of one
prime from each of the corresponding intervals
$(\exp w',\exp(2w')]$. Uniformly for
$L_Y^{B_*}\le z\le\exp(L_Y^{1-\kappa})$ one has
\begin{equation}\label{eq:hughes}
 \sum_{v\ge1}\left|\sum_{\substack{b\in\cA\\Y<bv+s\le2Y}}
                      (\Lambda-\Lambda_z)(bv+s)\right|
                           \ll Y L_Y^{-D'}.
\end{equation}
The companion estimate there replaces $\Lambda-\Lambda_z$
by a multiplicative function $g$ of modulus at most one
with $g(p)=-1$ for $p>\exp(L_Y^{1-\kappa})$. In particular
it holds for $\lambda$ and $\mu$.
We use the absolute value over $v$ and uniformity in the
chosen entries. The prime weights in Hughes's theorem
are all taken to be one. The integer $K$ is the same for
the finitely many fixed shifts under consideration.

\subsect{Selecting a product}
We first prove \eqref{eq:marked} with $D_s^*(qu)$ replaced
by $(\Lambda-\Lambda_z)(qu+s)$. All variables in this
proof are as in Lemma~\ref{lem:marked}. Let $D_1>D+5$
be fixed. We start with the common restriction
$Y<qu+s\le 2Y$ in place of $u\in I$, with
\[
       X_0 L^{-D_2}\le Y\le 4C_0 X_0
\]
where $D_2$ is a sufficiently large fixed constant depending
on $D_1$. Marking is always tested with the same list
\eqref{eq:marks}. We will save $L^{-D_1}$ on this range
and take $D_1$ large enough for a grid at the end.
Since $L_Y\gg L^\beta$ and $L_Y\ge h/2$ for large $x$,
the four starting points $2^i C\ell$ for $0\le i<4$
are admissible in \eqref{eq:hughes} for $C$ sufficiently
large, and the upper bound in \eqref{eq:marks} fits.
The requirement $\lambda_j\ge\log R$ merely skips some
initial entries. Once $D'$ is fixed take $B>B_*+1$.
Then $z=L^B$ lies in the prescribed range for all such $Y$.

In the sum over $q$ we may take arbitrary tests $F_q$
of modulus at most one, absorbing phases into them to
remove the outer absolute values. For a marked $u$ let
$J_0$ be its first $4K$ hit indices. Use the least residue
modulo $4$ containing at least $K$ indices of $J_0$ and
take the first $K$ such indices, forming $J_1$. For a
fixed possible $J_0$ put $\omega_j(u)=\#\{p\in\cB_j:p\mid u\}$
and
\[
 f_{J_0}(a)=
   \prod_{j\in J_0\setminus J_1}\ind_{\omega_j(a)>0}
   \prod_{\substack{j<\max J_0\\j\notin J_0}}\ind_{\omega_j(a)=0}
   \prod_{j\in J_1}\frac{1}{1+\omega_j(a)} ,
\]
where all indices belong to \eqref{eq:marks}.
Let $\cA$ correspond to $J_1$. It is a set permitted
in \eqref{eq:hughes} for the starting point of the selected
residue. The Ramar\'e identity in \cite[Lemma~2.3]{KC}
and \cite[Lemma~14]{Hughes} takes the form
\begin{equation}\label{eq:ramare}
 \ind_{u\ {\rm marked}}
      =\sum_{J_0}\sum_{\substack{b\mid u\\b\in\cA}}f_{J_0}(u/b)
\end{equation}
unless $p^2\mid u$ for some prime in the list. In fact only
the true $J_0$ can contribute. In each selected interval
the denominator is at least the number of choices and
equals it in the absence of squares. Hence the right
side is always between zero and one.

The number of integers $n\asymp Y$ for which $p^2\mid n-s$
for some $p>L^C$ is $O(Y L^{-C})$, by summing $O(Y/p^2)$
up to $p\ll\sqrt Y$. Each $n$ supplies at most $\tau_2(n-s)$
moduli. Cauchy's inequality, $\sum_{a\ll Y}\tau_2(a)^2\ll YL^3$
and the trivial $O(L)$ bound for the weights make this error
$O(YL^{-D_1-2})$ on increasing $C$.

For a fixed $J_0$ put $n=bv+s$ with $v=q(u/b)$.
Every selected prime exceeds $R$, so $E_R(u)=E_R(u/b)$.
Consequently the expression to be bounded is
\begin{equation}\label{eq:cofactor}
 \sum_v c(v)\sum_{\substack{b\in\cA\\Y<bv+s\le2Y}}
                         (\Lambda-\Lambda_z)(bv+s),\qquad
 c(v)=\sum_{\substack{q\mid v\\M\le q\le C_0M}}
       f_{J_0}(v/q)F_q(E_R(v/q)).
\end{equation}
We have $|c(v)|\le\tau_2(v)$. Discard $\tau_2(v)>L^{D_3}$
at cost
\[
   \ll L^{1-D_3}\sum_{a\ll Y}\tau_2(a)^3
      \ll YL^{8-D_3}.
\]
Indeed $b\mid n-s$, $\tau_2(v)\le\tau_2(n-s)$ and
$\tau_2^3\le\tau_8$. On the rest use \eqref{eq:hughes}
at cost $O(Y L^{D_3-\beta D'})$. There are
$O_K(\ell^{4K})$ choices for $J_0$. Taking $D_3>D_1+12$
and $\beta D'>D_1+D_3+4$ gives $O(Y L^{-D_1})$
in total. In this order of choices the losses in powers
of $L$ are independent of $K$.

\subsect{Moving intervals}
By dyadic subdivision, the same bound with $Y$ replaced
by $X_0$ holds for every common interval of $qu+s$ in
$(0,4C_0 X_0]$. For a prefix, the part left over below
$2X_0 L^{-D_2}$ costs $O(X_0 L^{2-D_2})$ by summing
$\tau_2(n-s)L$ for $n>s$. Take $D_2>D_1+3$ and subtract
two prefixes. For a varying interval of $u$ use a grid in
$n=qu+s$ of spacing at most $X_0 L^{-D-4}$ with
$O(L^{D+4})$ cells. Each cell has the common-interval
bound, with the test set to zero for moduli where it is
not used. Each of the two incomplete cells for each $q$
has $O(1+A L^{-D-4})$ points. Thus with $D_1>2D+10$
we have the asserted estimate for $\Lambda-\Lambda_z$.
The same reasoning allows any choices of open or closed
endpoints by accounting for at most two extra points per
$q$. For the sign versions of Lemma~\ref{lem:marked} apply
the companion estimate throughout the proof to this point.
All upper bounds used only the trivial $O(L)$ estimate for
the weight. This finishes those versions.

\subsect{The sieve weight at prescribed valuations}
For clarity we record the form of the fundamental lemma
used here and below. Suppose at most $j$ classes are
excluded at each prime $p\le W$, where $j$ is fixed.
Writing $\rho_p<p$ for their number, the count left in
an interval of length $N_1$ is, at level $D_4\ge W^2$,
\begin{equation}\label{eq:sieve}
 N_1\prod_{p\le W}(1-\rho_p/p)
      \big(1+O_j(\exp(-c_j\log D_4/\log W))\big)
           +O_j\big(D_4(\log(2D_4))^{j-1}\big).
\end{equation}
This follows from \cite[Theorem~3.6(b)]{Sieve} by Mertens'
theorem. The sieve density is at most $j/p$ and at most
$j/(j+1)$. The Chinese remainder theorem bounds the
squarefree remainder at $d$ by $\tau_j(d)$. In applying
the lemma we may use the integer parts of $D_4,W$. If all classes
are excluded at some prime we can take the count and
the main term to be zero.

Write $\ssg_{s,z}$ for the product truncated at $z$.
We claim that for each $q$ we may replace $\Lambda_z(qu+s)$
by $\ssg_{s,z}(qu)$ at cost $O_D(A L^{-D-2})$ in the
marked sum. When the list \eqref{eq:marks} is empty there
is nothing to show. Otherwise put $W=\exp U\ge R$.
Keep the entire vector of valuations of $u$ up to $W$,
which determines the test and the marking. It amounts
to prescribing the part $a$ of $u$ supported on those
primes. For $a\le A^{1/4}$, write $u=av$ and impose
\[
          p\nmid v\ (p\le W),\qquad p\nmid qav+s\ (p\le z)
\]
for the first weight, and only the first condition for
the second weight. The second weight is constant on this
set with value $\ssg_{s,z}(qa)$. If $p\mid q$ and $p\mid s$
for some $p\le z$, both weights vanish. In every other
case the sieve has dimension at most two. Apply
\eqref{eq:sieve} with $D_4=A^{1/4}$ in each case.
For the first weight multiply by $\prod_{p\le z}(1-1/p)^{-1}$.
The two main terms coincide, with value
\[
         \frac{|I|}{a}\ssg_{s,z}(qa)\prod_{p\le W}(1-1/p).
\]
Indeed, conditional on $v$ a unit at $p\le z$, the mean of
the normalized second exclusion is exactly $\sigma_{p,s}(qa)$.
This also gives the correct zero if $p=2$ and both $qa$ and $s$
are odd.

Both weights are $O(\ell)$, so after summing over $a$
the errors are
\[
             \ll A\ell \exp(-c h/\log W)+A^{1/2} L^2.
\]
For the tail $a>A^{1/4}$, count multiples of $a\le2A$
trivially by $2A/a$. With $\sigma=1/\log W$ we have
\[
 \sum_{\substack{a\ge1\\p\mid a\,\Rightarrow\,p\le W}}
                       a^{-1+\sigma}
   =\prod_{p\le W}(1-p^{-1+\sigma})^{-1}\ll\log W
\]
for large $W$, by $p^\sigma-1\ll\sigma\log p$ and
$\sum_{p\le W}(\log p)/p\ll\log W$. Thus the tail costs
$O(A\ell(\log W)\exp(-(\log A)/(4\log W)))$.
Since $h/\log W\gg L^{\beta(1-\theta)}$, all these errors
give the claim. In particular we incurred no loss depending
on the number of possible tests.

\subsect{Passing to prime indicators}
The full singular series costs a further $O(A\ell L/z)$
per $q$, absorbed by choosing $B>D+4$. Divide the
comparison just obtained by $\log(qu)$ using partial
summation in $u$ and the supremum over intervals. For
$qu+s$ prime this changes its weight to
$1+O_s(1/X_0)$. Proper prime powers in the relevant range
supply $O(X_0^{1/2+o(1)})$ pairs $(q,u)$ since each
$n$ supplies at most $\tau_2(n-s)$. These errors are
admissible as $\log X_0\gg L^\beta$. This proves
Lemma~\ref{lem:marked}.

\section{The cost of having too few prime factors}\label{sec:sieve}

When all coordinates of $\piv(J)$ are unmarked, we bound
the expansion of $\prod_{i\in J}|D_i|$ by using
$P_i+W_i$ in those rows. This leaves nonnegative sums
with each row carrying either $P_i$ or $W_i$. Call the
rows carrying $P_i$ prime rows. First restrict to tuples
with
\begin{equation}\label{eq:det}
                     s_j b_i\ne s_i b_j
             \qquad\text{for all distinct prime rows }i,j .
\end{equation}
This restriction is made only for the upper bound.
No such test entered the comparison of Section~\ref{sec:comp}.

\begin{lem}\label{lem:box}
On a dyadic box, require any set $\mathcal V$ of
coordinates to be unmarked. Under \eqref{eq:det}, the sum
of any of the above products is
\begin{equation}\label{eq:box}
 \ll \ell^{O(1)} V\prod_i(h'_i)^{-1}
                  \prod_{S\in\mathcal V}\delta_S,\qquad
 \delta_S=
 \begin{cases}
  1 & h_S<L^\beta,\\
  \min(1,\ell H/h_S^\theta)& h_S\ge L^\beta.
 \end{cases}
\end{equation}
Here the exponent on $\ell$ can depend on the fixed parameters
including $K$. For this estimate the product restriction
and the coprimalities in \eqref{eq:chain} can be dropped.
\end{lem}

\begin{proof}
Each model weight is $O(\ell/h'_i)$. For the other rows
sum the coordinates in order of decreasing $A_S$, fixing
an order for ties. At $u=a_S$ impose all remaining prime
conditions containing $u$. They are of the form
$c_i u+s_i$ with $c_i\ge1$ independent of $u$. In each
such row, $h_S\le h'_i\le N h_S$ since $u$ is the first
coordinate of the row in this order. The other remaining
prime conditions are independent of $u$. For the rows
being tested, the integers $c_i s_j-c_j s_i$ are nonzero
by \eqref{eq:det}. Keep \eqref{eq:det} for the rows
remaining after this step and drop cross conditions. All
these remaining tests depend only on later coordinates.

For $A=A_S$ sufficiently large in terms of the shifts
and $k$, each value tested exceeds $A^{1/32}$. Work only with $k+1<p\le A^{1/32}$, at a constant
cost in the Mertens products. Omit primes dividing a
coefficient, shift or nonzero determinant just described.
Their product is at most $x^{O_k(1)}$ for large $x$,
so the loss in products of inverse local densities is
at most $\ell^{O_k(1)}$, using $n/\ph(n)\ll 1+\log\log(3n)$.
At every other prime we exclude one distinct nonzero
class for each row under test.

If $S\in\mathcal V$, allow fewer than $4K$ intervals in
\eqref{eq:marks} to be hit. For each of the
$O_K((1+\ell)^{4K})$ possible choices exclude also the
zero class at primes in all the other intervals. They
are below $A^{1/32}$ for large $x$ when the list is
nonempty. By Mertens' theorem each interval left free
costs a bounded factor. For $h_S\ge L^\beta$ the product
of $1-1/p$ over the whole list is
\[
             \ll \min\left(1,\frac{C\ell+\log R}{h_S^\theta}\right)
                 \ll_{B,C}\delta_S.
\]
Indeed the intervals are consecutive, the first lower
logarithmic endpoint is at most twice $\max(C\ell,\log R)$,
and the last upper one exceeds $U/2$. If the list is empty
then $U<4\max(C\ell,\log R)$ and the bound still holds.
Outside the omitted primes, with $j$ rows under test,
$1-(j+1)/p\le (1-j/p)(1-1/p)$.

The upper bound in \eqref{eq:sieve} at level $A^{1/2}$
in dimension at most $k+1$ gives the factor
$O(\ell^{O(1)} A h_S^{-j})$, multiplied by $\delta_S$
when required. The additive error is absorbed since
$\delta_S\gg h_S^{-1}$ and $j\le k$. This works also
with no prime row at the step. Bounded $A$ costs only
a constant, with no marking restriction for large $x$.
Iterating proves \eqref{eq:box}.
\end{proof}

\subsect{Adding the boxes}
If $A_S=2^{n_S}$ and $0\le e_S\le1$, we use
\begin{equation}\label{eq:dyad}
 \sum_{\sum n_S=j}\prod_S(1+n_S)^{-e_S}
     \ll (1+j)^{N-1-\sum e_S}(1+\log(1+j))^{N-1}.
\end{equation}
One index is at least $j/N$ and is determined by the
others. Sum the remaining indices independently using
$\sum_{n\le j}(1+n)^{-e}\ll(1+j)^{1-e}(1+\log(1+j))$.
After multiplication by $2^j$ and summation over
$0\le j\le L/\log 2$, the bound is
$O(x L^{N-1-\sum e_S}\ell^{N-1})$.

Retain any $k$ distinct coordinates from $\piv(J)$
for $\mathcal V$. On each we use
\[
             \delta_S\ll \ell H L^{\beta/2+1/2-\theta}
                                            h_S^{-1/2}.
\]
It remains to distribute the exponents in $\prod_i(h'_i)^{-1}$
without exceeding one in any coordinate, including the
half powers just placed. For $k\ge3$ use
\[
           (h'_i)^{-1}\le h_{\{i\}}^{-1/2}
                                h_{\{i,i+1\}}^{-1/2}
\]
with cyclic indices. These $2k$ coordinates are distinct.
For $k=2$ and $J=[2]$ assign half of each row to its
singleton and half to the common coordinate. For
$J=\{i\}$ split row $i$ in the same way, and assign
the entire other row to its singleton. In each case
$\sum e_S=3k/2$. Now \eqref{eq:dyad} gives the bound
\[
      \ll x L^r (H/\sqrt L)^k
                     L^{k(\beta/2+1/2-\theta)}\ell^{O(1)}.
\]
Choose $\beta$ small enough and $\theta$ close enough
to $1/2$ that the last power of $L$ is less than
$L^{\eps/2}$.

\subsect{Proportional rows}
We show by induction that, without marking restrictions,
any of the nonnegative sums with prime and model rows on
the original domain is $O(x L^r\ell^{O(1)})$.
Under \eqref{eq:det} this follows from Lemma~\ref{lem:box}
with $\mathcal V$ empty and \eqref{eq:dyad}, assigning
each exponent one to its singleton. This includes $k=1$
with $r=N-k-1$ and proves the base case.

If \eqref{eq:det} fails, delete one of the two proportional
prime rows. Its $b_j$ is determined by the other one,
and its indicator is at most one. The least common multiple
of the remaining divisors divides the old one.
By \eqref{eq:reconstruct} there is at most one extension
for the specified pair, keeping $a_\varnothing$ unchanged
when present. The induction bound is
\[
                   \ll x L^{r-\rho}\ell^{O(1)},
 \qquad \rho=2^{k-1}-1 .
\]
This completes the induction. In the unmarked part we may
therefore discard all marking restrictions on these tuples
and use this last bound, since $\rho\ge k/2$. Combining
with Section~\ref{sec:comp} proves Proposition~\ref{prop:comp}.

\section{Liouville signs and products of shifted monomials}\label{sec:systems}

The number of useful coordinates in Section~\ref{sec:comp}
can be read from the incidence of variables in products.
Here are two consequences of the comparison. The first
retains the domain of the moments. The second isolates
the incidence condition on boxes.

In each row take $T_i(b)$ to be $P_i(b)$ or $f_i(b+s_i)$
with $f_i=\lambda$ or $\mu$. Extend the latter functions
by zero on nonpositive integers. Let $a$ be the number of
prime rows.

\begin{cor}\label{cor:sign}
For $0\le a<k$, the domain, notation and tests of
Proposition~\ref{prop:comp} give
\begin{equation}\label{eq:sign}
       \sum{}^*\Phi(t,E)\prod_i T_i(b_i)
            \ll_\eps x L^{N-a-1+\eps}(H/\sqrt L)^k .
\end{equation}
In particular, for even $k\ge2$ and $f=\lambda$ or $\mu$,
\[
  \sum_{n\le x}\left|\sum_{b\mid n} f(b+s)\right|^k
              \ll_{s,\eps} x L^{2^k-1-k/2+\eps}
                      \qquad(s\ne0).
\]
\end{cor}

\begin{proof}
Set the model weights of the sign rows to zero. Every
surviving set of discrepancies contains these rows.
The marked comparison holds by Lemma~\ref{lem:marked},
using its sign version if the selected row carries a sign.
In the unmarked bound discard the signs. Only the $a$
prime or model rows need logarithmic denominators in
Lemma~\ref{lem:box}. In \eqref{eq:dyad} omit the assignments
for the sign rows, leaving a total exponent $a+k/2$.
The induction for proportional rows deletes only a prime
row, decreasing $N-a-1$ by the same $\rho$ as before.
This proves \eqref{eq:sign}. Take all sign rows equal,
$Z=1$, $\Phi=1$ and include the empty coordinate for the
last assertion.
\end{proof}

\subsect{Monomials with shared variables}
Take $l$ variables $u_j$ and nonempty sets
$I_i\subseteq[l]$, $1\le i\le k$. Write
\[
 b_i(u)=\prod_{j\in I_i}u_j,\qquad
 \kappa_*=\min_{\varnothing\ne J\subseteq[k]}
       \#\{j\in[l]:\#\{i\in J:j\in I_i\}=1\}.
\]
Thus every nonempty subfamily must have at least
$\kappa_*$ variables occurring just once in it.
For the box $\mathcal B=\prod_{j=1}^l[A_j,2A_j)$ let
$V=\prod_j A_j$. No coprimality conditions are imposed.
Define the local product
\[
 \mathfrak S=\prod_p (1-1/p)^{-k}
        \pp_{u\in\mathbb F_p^l}\left(
              \prod_i(b_i(u)+s_i)\ne0\right),
\]
where the $u_j$ are uniform independent residues.

\begin{thm}\label{th:box}
Suppose $\kappa_*>0$, $A_j\ge x^\delta$ and $V\le x$
with $\delta>0$ fixed. If $a<k$, then
\begin{equation}\label{eq:boxsigns}
        \sum_{u\in\mathcal B}\prod_i T_i(b_i(u))
                   \ll_{\delta,l,\eps} V L^{-a-\kappa_*/2+\eps}.
\end{equation}
If $a=k$, then
\begin{equation}\label{eq:boxprimes}
 \sum_{u\in\mathcal B}\prod_i P_i(b_i(u))
    =\mathfrak S\int_{\mathcal B}
            \frac{\dd u}{\prod_i\log b_i(u)}
          +O_{\delta,l,\eps}(V L^{-k-\kappa_*/2+\eps}).
\end{equation}
The sums are over integer points. The infinite product
converges, with a possible zero from a local obstruction. For
example, $u+1$ and $uv+2$ cannot both be odd.
\end{thm}

\begin{proof}
Take $Z=1$. In each term with discrepancies retain
$\kappa_*$ coordinates belonging to just one discrepancy
row. The first marked choice works as in Section~\ref{sec:comp}
since each variable occurs to the first power whenever
present. When all the retained coordinates are unmarked,
the proof of Lemma~\ref{lem:box} gives
$O(V\ell^{O(1)} L^{-a-\theta\kappa_*})$, as every
$\log A_j\asymp_\delta L$. The sets $I_i$ are distinct
by the two-row condition. A proportionality between
two rows fixes a variable of their symmetric difference
once all other variables are fixed. Such tuples cost
$O(V x^{-\delta}\ell^k)$ in the absolute bound.
Taking $\theta$ sufficiently close to $1/2$ proves
\eqref{eq:boxsigns} and the comparison in \eqref{eq:boxprimes}.

For the term with only model weights truncate the products
at $z=L^B$, $B$ as large as needed. In each coordinate,
the valuations at primes $p\le z$ can be replaced by
independent geometric variables of masses $(1-1/p)p^{-v}$,
and the size sum by Lebesgue measure. The error on a side
is $O_D(A_j L^{-D})$ against any bounded test of modulus
at most one in the valuations, uniformly on subintervals.
Indeed the sieve calculation in Section~\ref{sec:marks}
with $W=z$ and only the exclusions $p\nmid v$ gives
main mass $|I|\prod_{p\le z}(1-1/p)/d'$ on a subinterval
$I$ for prescribed part $d'$ supported on these primes.
The tail bound applies also to the geometric model.
Use partial summation for the logarithmic denominators
and replace the sides successively. The remaining factors
are bounded by $O(\ell^k)$ for all valuation vectors,
by Mertens' theorem at $z$.

To identify the product of expectations fix $p\le z$ and
condition on which variables vanish modulo $p$.
Among rows with nonvanishing monomials the monomial values
are independent uniform units. Indeed any remaining
subfamily of these rows has a unit variable occurring
just once. Averaging over that variable makes the value
in its row uniform independently of the other rows.
Remove the row and repeat. On the other rows the monomial
value is zero. Thus the product of the $\sigma_{p,s_i}$
is precisely the conditional mean of the normalized
prime exclusions. For large $p$ a monomial vanishes
with probability $O_l(1/p)$, and if all are nonzero every
factor differs from one by $O(p^{-2})$. In all cases
each factor is $1+O(1/p)$ for $p\nmid\prod_i s_i$.
The expected factor is therefore $1+O_{k,l}(p^{-2})$.
Extending the product costs $O(1/z)$, as required.
\end{proof}

\subsect{A forest of pairs}
Take a finite forest with at least two edges and use one
variable per vertex, with $I_i$ the two endpoints of an
edge. Every nonempty subforest has at least two leaves,
and one edge has exactly two. Thus $\kappa_*=2$.
With every shift equal to one, $\mathfrak S>0$ since
the origin works modulo every prime. For example, on a
path of two edges, \eqref{eq:boxsigns} gives
\[
   \sum_{X\le u,v,w<2X}\lambda((uv+1)(vw+1))
               \ll_\eps X^3(\log X)^{-1+\eps}.
\]
One may also require $wz+1$ to be prime on adjoining a
fourth vertex $z$ in the same interval. The corresponding
bound is $O_\eps(X^4(\log X)^{-2+\eps})$.
Take $x=X^l$ in both examples.

The leading form $uv^2w$ in the first example is singular
on $v=0$ and has Birch rank one. Thus it lies outside the
rank range in Wang and Yang \cite[Theorem~1.1]{WY} for
dynamical Chowla averages. Our argument uses distinct
variables within each monomial. It does not specialize to
a quadratic in a single variable. Even for a cycle of
distinct pairs the full family has no variable occurring
only once. There is also a local obstruction to the
argument for such a cycle. For the triangle with all shifts
one, the true local factor at $3$ is $15/8$. The model
treating the three edge products as independent given
the zero vertices would give $7/4$. Indeed, if all
vertices are units, avoiding $-1$ on the three edges
requires the three units to be equal. The conditional
probability is $1/4$ in place of $1/8$. All other
cases give forests after removal of the zero vertices.
Of the $27$ residue triples, $7$ have at most one unit,
$6$ have two equal units and $2$ have three equal units.
These are exactly the admissible triples. The difference
after normalization is
$(3/2)^3(2/3)^3(1/4-1/8)=1/8$.

\section{Integrals near the faces}\label{sec:faces}

We turn to the sum with the model weights $W_i$. In
passing from sums to integrals, a coordinate of bounded
size contributes first on the face where its logarithmic
size is zero. On such a face several denominators
$g_i$ may become small together. We give bounds that
also cover derivatives of the denominators.

For $D\subsetneq\cC$ of size $b$, let $\cH_D$ be the
face of $\cH$ on which $\omega_S=0$ for $S\in D$.
Use the measure of Section~\ref{sec:local} on the remaining
coordinates, with mass one on a vertex. Write
$v_+=\max(v,0)$ and recall $\rho=2^{k-1}-1$.

\begin{lem}\label{lem:face}
Let $a_i\ge0$ be integers with $\sum_i a_i=a$,
and let $0<\delta<1/2$. Then
\begin{equation}\label{eq:facebound}
 \int_{\cH_D}\prod_i(g_i(\omega)+\delta)^{-1-a_i}\dd\omega
 \ll_a (1+\log(1/\delta))^k \delta^{-(b+a-\rho)_+}.
\end{equation}
If $b+a<\rho$, the integral with $\delta$ removed
from the denominators converges, and
\begin{equation}\label{eq:facecut}
 \int_{\substack{\omega\in\cH_D\\\min_i g_i(\omega)\le\delta}}
       \prod_i g_i(\omega)^{-1-a_i}\dd\omega
 \ll_a (1+\log(1/\delta))^k\delta^{\rho-b-a}.
\end{equation}
\end{lem}

\begin{proof}
For each nonempty set $I$ of rows,
\begin{equation}\label{eq:hall}
   \#\{S:S\cap I\ne\varnothing\}=2^k-2^{k-|I|}
                                  \ge |I|+\rho .
\end{equation}
Equality holds at $|I|=1$, and the count increases by
at least one at every step. Sort the $g_i$ into dyadic
ranges $g_i\asymp 2^{-l_i}$ with $l_i\ge0$. For
\eqref{eq:facebound} stop at $\delta$, putting smaller
values, including zero, in the last range.
For \eqref{eq:facecut} the zero sets have measure zero
because $b<\rho$. The measure at a fixed tuple of levels
is at most a constant times
\[
             2^{-\sum_{S\notin D}\max_{i\in S} l_i}
\]
with empty maximum zero. Indeed
$\omega_S\ll 2^{-\max_{i\in S}l_i}$ and one coordinate
of size at least $1/N$ can be eliminated, with a bounded
loss. Apply \eqref{eq:hall} successively to the sets
$I_j=\{i:l_i\ge j\}$ for $1\le j\le l_*=\max_i l_i$,
subtracting at most $b$ at each step. This gives
\[
   \sum_{S\notin D}\max_{i\in S}l_i
                 \ge \sum_i l_i+(\rho-b)l_* .
\]
The integrand is $O_a(2^{\sum l_i+a l_*})$. Sum the
$O_k((1+l_*)^{k-1})$ level tuples at each maximum, up to
$\log_2(1/\delta)+O(1)$ in the first case, and from
$\log_2(1/\delta)-O(1)$ to infinity in the second.
\end{proof}

We will also need a discrete bound. Uniformly for
$1\le T\le L/4$,
\begin{equation}\label{eq:discrete}
 \frac1{x L^r}
    \sum_{\min_i\log b_i\le T}{}^*\prod_i W_i(b_i)
              \ll \ell^{O(1)}(T/L)^\rho .
\end{equation}
To see this use the boxes of Section~\ref{sec:comp} with
$A_S=2^{n_S}$ and $\sum n_S=j$. The total for
$j<L/(2\log 2)$ is $O(\sqrt x L^{O(1)})$ before
normalization. For each larger $j$ apply the same levels
argument with $D$ empty to
$\omega_S=(1+n_S)/(j+N)$. A bound $\omega_S\le u$
allows $O_k(ju)$ choices for $n_S$ whenever the set is
nonempty. A coordinate at least $1/N$ is determined
by the others. Thus the number of grid points in a
level tuple has the previous bound for the measure
multiplied by $O_k(j^{N-1})$. A box contributes
$O(2^j\ell^k L^{-k}\prod_i g_i(\omega)^{-1})$ and
$\min_i g_i(\omega)\ll T/L$ on the boxes in question.
The proof of \eqref{eq:facecut}, with the total integral
bound when $T/L$ is bounded below, gives
\eqref{eq:discrete} on summing in $j$.

\section{Convolution of the harmonic measures}\label{sec:harmonic}

In multivariable multiplicative sums the powers of $\log x$
can often be read from a multivariable Dirichlet series.
See, for example, de la Bret\`eche \cite{Bret} and
Essouabri, Salinas Zavala and T\'oth
\cite[Theorem~2]{EST} for box averages. Here we need a
product cutoff, the singular densities $1/g_i$ and a
uniform estimate for weights depending arbitrarily on the
observed valuations. We isolate the one-dimensional
harmonic measures and retain the other factors in an
absolutely convergent convolution.

\subsect{Removing the geometric factors}
Let $\delta_u$ denote a unit mass at $u$ and let $\eS_S$
be the coordinate vectors. For $v\in\mathbb N_0^N$, set
\[
  w_p(v)=\ind_{\{S:v_S>0\}\ {\rm a\ chain}}
                \prod_i\sigma_{p,s_i}\left(p^{\sum_{S\ni i}v_S}\right).
\]
The condition allows the empty chain.
Define
\[
   R_Z=\prod_{p\le Z}(1-1/p),\qquad
   \eta_Z=R_Z^{-1}
           \sum_{\substack{a\ge1\\p\mid a\,\Rightarrow\,p>Z}}
                  \frac{\delta_{\log a}}a .
\]
Let $\mu_Z$ put mass $\prod_i\ssg_{s_i}(b_i)/\prod_S a_S$
at $((\log a_S)_S,E)$ for each tuple satisfying
\eqref{eq:chain}, without a size restriction. Then
\begin{equation}\label{eq:conv}
                 \mu_Z=\nu_Z*\eta_Z^{\otimes N}
\end{equation}
where convolution adds the logarithmic coordinates
and keeps the observations. The signed measure $\nu_Z$
is defined by the following independent local convolutions.
For $p\le Z$ take mass
\begin{equation}\label{eq:lowp}
               (1-1/p)^N w_p(v)p^{-|v|}
\end{equation}
at $v\log p$ with observation $v$ at $p$.
For $p>Z$ take mass $w_p(v)p^{-|v|}$ at $v\log p$
with no observation and convolve this local measure with
\begin{equation}\label{eq:highp}
       \mathop{*}_{S\in\cC}
       \left(\delta_0-p^{-1}\delta_{(\log p)\eS_S}\right).
\end{equation}
Geometric inversion in each coordinate proves
\eqref{eq:conv}. For $p\le Z$, using
$\sigma_{p,s_i}(p^e)=(1-1/p)^{-1}c_{p,i}(e)$ and
\eqref{eq:reconstruct} identifies \eqref{eq:lowp}
with \eqref{eq:ep}, including the extra geometric exponent
when present. For $p>Z$ the local mass after inversion
is also $A_p$. Thus the projection of $\nu_Z$ onto
the observations is $\cA_\sft$ times the law of $\bE$.

For some $c>0$ depending only on $k$,
\begin{equation}\label{eq:exp}
             \int \exp(c|w|/H)\dd|\nu_Z|(w,E)\ll 1.
\end{equation}
For $p>Z$, $p\nmid 2\prod_i s_i$, the constant term
is $1+O_k(p^{-2})$. At degree one the coefficient
at $\eS_S\log p$ is
$(w_p(\eS_S)-w_p(0))/p=O_k(p^{-2})$.
The total cost of terms of degree at least two with
the exponential weight is $O_k(p^{-2+2c})$, by summing
a geometric series in each coordinate, including the
finite differences \eqref{eq:highp}. Take $c<1/4$.
For $p\le Z$ the increase over the mass $A_p$ is
$O_k((p^{c/H}-1)/p)$, by the same series. This is
summable uniformly since $p^{c/H}-1\ll(\log p)/H$
and $\sum_{p\le Z}(\log p)/p\ll H$. The remaining
primes cost bounded constants. This proves \eqref{eq:exp}
and absolute convergence of the signed factors, also
when individual constant terms vanish. The identity
\eqref{eq:conv} then holds on every bounded set, since
only finitely many $a_S$ occur there.

\subsect{The correction in one dimension}
Fix a precision $A>0$ and take $T=C_1H\ell$ for $C_1$
sufficiently large. Put
\[
          \Delta=(\eta_Z-\dd u)|_{[0,T]},
   \qquad \mathcal R=(\eta_Z-\dd u)|_{(T,\infty)}
\]
where $\dd u$ is Lebesgue measure on $[0,\infty)$.
The following bounds hold, with $\gamma$ Euler's constant.
\begin{align}
  \eta_Z([0,v])&\ll H+v,\quad \|\Delta\|_{\rm TV}\ll T,\quad
          \sup_{v>T}|\mathcal R((T,v])|\ll_A L^{-A},\label{eq:tails}\\
  \int u^j\dd\Delta(u)&=d_j(Z)+O_{A,j}(L^{-A})
                           \qquad(0\le j\le \rho),                 \label{eq:moments}\\
  d_j(Z)&=\left.(-\partial_z)^j
    \left(\zeta(1+z)\prod_{p\le Z}
             \frac{1-p^{-1-z}}{1-1/p}-\frac1z\right)\right|_{z=0},
                                                               \label{eq:dj}\\
  d_0(Z)&=\gamma+\sum_{p\le Z}\frac{\log p}{p-1},\qquad
              d_j(Z)\ll_j H^{j+1}.\label{eq:dm}
\end{align}
Here the total variation norm is the mass of the absolute
measure. The first bound follows by the Euler product for
$Z<p\le\e^v$ and Mertens' theorem, including when that
product is empty.

For the other estimates put $P_Z=\prod_{p\le Z}p$.
Inclusion-exclusion gives
\[
   \eta_Z([0,v])=R_Z^{-1}
    \sum_{\substack{d\mid P_Z\\d\le\e^v}}
     \frac{\mu(d)}d \left(v-\log d+\gamma+O(d\e^{-v})\right).
\]
Extending the main term to all $d\mid P_Z$ gives
$v+d_0(Z)$. For the errors note that
\[
       R_Z^{-1}\sum_{d\mid P_Z}d^{-1+1/(4H)}\ll H^2 ,
\]
by the same product estimate used in \eqref{eq:exp}.
For $d\le\e^v$ use $d\e^{-v}\le(d\e^{-v})^{1/(4H)}$.
For $d>\e^v$ use $1+\log(d\e^{-v})\ll H(d\e^{-v})^{1/(8H)}$.
Thus
\begin{equation}\label{eq:cum}
       \eta_Z([0,v])=v+d_0(Z)+O(H^3\e^{-v/(8H)}).
\end{equation}
For real $z>0$ the expression in parentheses in
\eqref{eq:dj} is the Laplace transform of $\eta_Z-\dd u$.
By partial summation using \eqref{eq:cum}, its part on
$(T,\infty)$ and its first $\rho$ derivatives at $0^+$
are $O_A(L^{-A})$ after increasing $C_1$. This proves
\eqref{eq:moments}. On $|z|=c/H$ for small $c$, the product
in \eqref{eq:dj} is bounded because
$|p^{-z}-1|\ll |z|\log p$ for $p\le Z$.
The pole at zero cancels, so Cauchy's estimate gives
\eqref{eq:dm}.

\section{Formula for the coefficients}\label{sec:coef}

For $D\subsetneq\cC$, $b=|D|$ and $\omega\in\cH_D$ put
\[
  f(t,E)=\frac{\Phi(t,E)}{\prod_i g_i(t)},\qquad
  G_D(w,y;\omega,E)=
       (1-|w|-y)^{N-b-1}
             f\big(w+(1-|w|-y)\omega,E\big).
\]
Here $w\ge0$, $y\ge0$, $|w|+y<1$, and the denominators
are required to be positive. The radial sum $|w|$ is
linear in $w$. Write $P_{D,h}(w,y;\omega,E)$ for the
degree $h$ homogeneous part of the Taylor expansion of
$G_D$ at $(w,y)=(0,0)$. Equivalently it is the $h$-th
derivative in $\lambda$ at $0^+$ of $G_D(\lambda w,\lambda y;
\omega,E)$ divided by $h!$. On a face one may take limits
of Taylor's formula on parallel segments in the interior
using continuity of the derivatives up to the face. For $b+h<\rho$ the coefficients
are integrable in $\omega$ by Lemma~\ref{lem:face}.

Let $\mathcal L_D$ act linearly on polynomials in $y$
and $u_S$, $S\in D$, by
\[
     y^l\prod_{S\in D}u_S^{l_S}
                    \quad\longmapsto\quad
     l!\prod_{S\in D}d_{l_S}(Z).
\]
Our formula for $0\le j<m$ is
\begin{equation}\label{eq:formula}
\begin{split}
 c_j(\Phi,Z)=
 \sum_{\substack{D\subseteq\cC\\ b=|D|\le j}}
       \int\dd\nu_Z(v,E)\int_{\cH_D}\dd\omega\,
         \mathcal L_D\left[
             P_{D,j-b}\left(v+\sum_{S\in D}u_S\eS_S,y;
                                    \omega,E\right)\right].
\end{split}
\end{equation}
The summand for $D$ records the harmonic corrections in
precisely those $b$ coordinates. The variable $v$ gives the
translation from the local factors and $y$ measures how
far the sum of all the logarithms is below $L$.

By \eqref{eq:exp} the moments of $|v|$ of order $l$ are
$O_l(H^l)$ even in absolute measure. Since a correction
of degree $l_S$ costs $O(H^{l_S+1})$ in \eqref{eq:dm},
we have $c_j(\Phi,Z)\ll H^j$. The only term at $j=0$
uses $D=\varnothing$, $P_{D,0}=f(\omega,E)$ and the
projection of $\nu_Z$ found in Section~\ref{sec:harmonic}.
This gives \eqref{eq:law}.

\begin{prop}\label{prop:model}
For any integer $1\le m'\le\rho$ and a test as in
Theorem~\ref{th:joint} with $m'$ in place of $m$,
\begin{equation}\label{eq:model}
 \frac1{x L^r}\sum{}^*\Phi(t,E)\prod_iW_i(b_i)
   =\sum_{j=0}^{m'-1}\frac{c_j(\Phi,Z)}{L^j}
               +O\left(\ell^{O(1)}(H/L)^{m'}\right).
\end{equation}
The coefficients are given by \eqref{eq:formula} up to
$j=m'-1$.
\end{prop}

\begin{proof}
Choose $T=C_1H\ell$ as in Section~\ref{sec:harmonic}
and put $\delta=T/L=o(1)$. Choose a positive smooth
function $\chi$ on $[0,\infty)$ equal to $1/u$ for
$u\ge1$. In $f$ replace each $1/g$ by
$\delta^{-1}\chi(g/\delta)$ and call the result $f_\delta$.
The new factor is $O(1/(g+\delta))$ and therefore
$O(L/\max(1,\log b_i))$ at $g=\log b_i/L$. Outside
$\min_i\log b_i\le T$ this last comparison is equality
with constant one. By \eqref{eq:discrete} we may thus
write the left side of \eqref{eq:model} as
\begin{equation}\label{eq:radial}
 L^{1-N}\int_{|u|\le L}\e^{|u|-L}
   f_\delta(u/L,E)\dd(\nu_Z*\eta_Z^{\otimes N})(u,E)
                      +O(\ell^{O(1)}\delta^\rho).
\end{equation}
This uses $r+k=N-1$ and the reciprocal weights in
\eqref{eq:conv}.

We can restrict $\nu_Z$ to $|v|\le T$ and replace each
$\eta_Z$ by $\dd u+\Delta$ at a total cost $O_A(L^{-A})$
for any fixed $A$, on increasing $C_1$. Indeed the masses
of the other factors on the integration region are
polynomially bounded in $L$, by \eqref{eq:exp} and
\eqref{eq:tails}. The first restriction follows from
\eqref{eq:exp}. For the replacement use \eqref{eq:tails}
at a higher precision and partial summation on each fibre.
The variation of the integrand in one coordinate, including
the cutoff jump, is $O(L^{k+2})$ by $\delta^{-1}\le L$
and the first derivatives of $f_\delta$. The observation
$E$ stays fixed on this fibre.

Expand the product according to the set $D$ of coordinates
carrying $\Delta$. When all coordinates do so, $|u|\le(N+1)T$
gives exponential decay. Otherwise write
\[
                  \widetilde w=v+\sum_{S\in D}u_S\eS_S
\]
where $u_S$ denotes the variable of the correction, and
integrate the other $N-b$ variables in their sum and their
direction $\omega\in\cH_D$. With $y=L-|u|$, their sum
is $L-|\widetilde w|-y$. Its power $N-b-1$ is the
Jacobian. Thus the term for $D$ is the integral of
\[
      L^{-b}G_{D,\delta}(\widetilde w/L,y/L;\omega,E)
           \dd\nu_Z(v,E)\prod_{S\in D}\dd\Delta(u_S)\,
               \e^{-y}\dd y\,\dd\omega ,
\]
where $G_{D,\delta}$ uses $f_\delta$. We may take
$0\le y\le T$ in place of $0\le y\le L-|\widetilde w|$
at cost $O_A(L^{-A})$ by the exponential weight.
The prefactor $L^{-b}$ together with the total variations
of the corrections costs $O(\delta^b)$.

Along the segment from $(0,0)$ to $(\widetilde w/L,y/L)$
the argument of each denominator is at least
$g_i(\omega)/2$ for large $x$. Every derivative of
$G_{D,\delta}$ of order $l\le m'$ is therefore bounded
by a constant times a sum of products
\[
           \prod_i(g_i(\omega)+\delta)^{-1-a_i},
                       \qquad \sum_i a_i\le l .
\]
When $b\ge m'$, use $l=0$ and \eqref{eq:facebound}.
The result is $O(\ell^k\delta^{b-(b-\rho)_+})$,
which suffices since $m'\le\rho$.

When $b<m'$, expand to degree $m'-b-1$.
By \eqref{eq:facebound} the derivatives of order $m'-b$
are integrable with a bound $O(\ell^k)$ uniform along
the segment. Thus the Taylor remainder costs
$O(\ell^k\delta^b\delta^{m'-b})$. At degree $h<m'-b$
remove the regularization in the derivatives at zero.
The change is supported on $\min_i g_i(\omega)\le\delta$.
There its integral, including the homogeneous arguments,
is $O(\ell^k\delta^h\delta^{\rho-b-h})$ by
\eqref{eq:facecut}. Multiplication by $O(\delta^b)$
makes this admissible too.

Finally restore the full $v$ and $y$ integrals in the
polynomials by \eqref{eq:exp} and exponential decay.
Replace the moments of $\Delta$ using \eqref{eq:moments}.
At any fixed precision these operations cost $O_A(L^{-A})$
for $C_1$ sufficiently large. Integrating $y^l$ gives $l!$.
Homogeneity supplies $L^{-h}$, so terms of degree $h$
contribute at $j=b+h$. This proves \eqref{eq:formula}
and \eqref{eq:model}.
\end{proof}

Taking $m'=m$ and applying Proposition~\ref{prop:comp}
proves Theorem~\ref{th:joint}, since
$(H/L)^m\le (H/\sqrt L)^k$. For a test as in
Proposition~\ref{prop:comp} one can still take $m'=1$
in \eqref{eq:model}. In the proof the first differences
of the numerator are then bounded by the Lipschitz
condition, and only the denominators need differentiation.
This gives \eqref{eq:law} as the main term with error
$O_\eps(L^\eps((H/\sqrt L)^k+H/L))$ for the prime count.

\section{Why the second coefficient is positive}\label{sec:sign}

Take $k\ge3$, $\Phi=1$, $Z=1$, and retain either
choice of $\cC$. Write $f(\omega)=1/\prod_i g_i(\omega)$
and put
\[
 I=\int_{\cH}f,\qquad
 I_i=\int_{\cH}\frac{f}{g_i},\qquad
 I^{(S)}=\int_{\cH_{\{S\}}}f .
\]
These are finite by Lemma~\ref{lem:face} because $\rho>1$.
They are strictly positive. We first show
\begin{equation}\label{eq:faceidentity}
                       I^{(S)}=r I+\sum_{i\in S} I_i .
\end{equation}
Differentiate the integral of $f$ over $\omega_S\ge h$
in $\cH$ at $h=0^+$. Slicing parallel to $\omega_S=0$
gives $-I^{(S)}$. Indeed on the slice the change of
variables from the face has Jacobian $(1-h)^{N-2}$
and the integrand is at most $(1-h)^{-k}$ times the
integrand on the face. Alternatively set
$\omega=h\eS_S+(1-h)\omega'$ with $\omega'\in\cH$.
The Jacobian is now $(1-h)^{N-1}$. On differentiating,
homogeneity gives $-r I$ and the derivative of the
translation gives $-\sum_{i\in S} I_i$. The integrable
majorants $O(f+\sum_i f/g_i)$ justify this differentiation.

\subsect{Three contributions}
For each $p$ use angle brackets $\langle\,\cdot\,\rangle_p$
for expectation under \eqref{eq:lowp} divided by $A_p$,
including all coordinates. Define
\begin{equation}\label{eq:dshift}
   D_S'=\sum_p(\log p)
                 \left(\frac1{p-1}-\langle v_S\rangle_p\right).
\end{equation}
Here $v_S$ denotes the coordinate exponent. For the empty
coordinate $D'_\varnothing=0$. The signed first moment
of $\nu_1$ in coordinate $S$ is $-\cA_\sft D'_S$.
Indeed, normalizing the local mass, the factor for $S$
in \eqref{eq:highp} has mean $-(\log p)/(p-1)$ and the
positive measure before inversion has mean
$(\log p)\langle v_S\rangle_p$. Absolute convergence
follows from the degree-one cancellation in the proof
of \eqref{eq:exp}.

In \eqref{eq:formula} the derivative in $y$ at zero
integrates to $-rI$ by homogeneity. The derivative in
$w_S$ integrates to $-I^{(S)}$ by \eqref{eq:faceidentity}.
The correction with $D=\{S\}$ has mass $d_0(1)=\gamma$.
Write $c_1$ for the coefficient with constant test and
$Z=1$, for either collection. We obtain
\begin{align}
 \frac{c_1}{\cA_\sft}
     &=-r I+\sum_{S\in\cC}(\gamma+D'_S) I^{(S)} \notag\\
     &=r I\left(N\gamma-1+\sum_{S\in\cC}D'_S\right)
       +\sum_{i=1}^k I_i
               \left(2^{k-1}\gamma+\sum_{S\ni i}D'_S\right).
                                                   \label{eq:secondary}
\end{align}
Individual terms in \eqref{eq:dshift} can be negative.
For example, at $p=2$ with all shifts odd, every $e_i$
is positive. The exponent $v_{[k]}=\min_i e_i$ is then at
least one, and strictly larger with positive probability.
In contrast, at a prime dividing every shift the nonempty
coordinates have exponent zero. We show that each grouped
sum of $D'_S$ in the last line of \eqref{eq:secondary}
is nonnegative, prime by prime.

\subsect{The local distribution under a change of weight}
Fix $p$, set $t=1/(p-1)$ and start with a geometric
variable $V$ of law $(1-1/p)p^{-v}$ at $v\ge0$. Put
$X=V+1-t$, and use $\E_h$ for expectation after weighting
by $X^h$ and normalizing. Take $h=h_p$. Call a row active
if $p\nmid s_i$. Inactive rows have $e_i=0$. Given $V$
under this tilted law, take the $e_i$ in active rows
independently on $0,\ldots,V$ with weights
$1-t,1,\ldots,1$. For $h>0$ the case $X=0$ has
probability zero. For $h=0$ there is no draw to make.

This is the summation giving \eqref{eq:local} in reverse.
Conditional on $e$, $V-\max_i e_i$ is geometric of mean
$t$. Hence
\begin{equation}\label{eq:means}
 \left\langle\sum_{S\ne\varnothing}v_S\right\rangle_p
       =\E_h V-t,\qquad
 \left\langle\sum_{S\ni i}v_S\right\rangle_p
       =\E_h\frac{V(V+1)}{2X}\quad(i\text{ active}).
\end{equation}
Set the ratio to zero at $X=0$. Both functions of $V$
on the right are increasing. Their expectations are
nondecreasing in $h$, since the step from $h$ to $h+1$
weights by the increasing variable $X$, whose covariance
with each function is nonnegative. It will therefore
suffice to prove
\begin{equation}\label{eq:tilt}
             \E_k V\le\E_k\frac{V(V+1)}X\le 2^k t.
\end{equation}
The first inequality is pointwise. With the second,
\eqref{eq:means} gives bounds $(2^k-1)t$ for the
nonempty-coordinate sum and $2^{k-1}t$ for each row.
These are exactly the terms to subtract in
\eqref{eq:dshift} after grouping.

\subsect{A polynomial recurrence}
Now let $0<t\le1$ vary, giving $V$ probability
$t^v/(1+t)^{v+1}$ at $v$. With respect to this
untilted law put
\[
        U_j=\E X^j,\qquad
        V_j=\E[V(V+1)X^{j-1}]\quad(j\ge1),\qquad
        R_j=2^j t U_j-V_j .
\]
For $u=t(1+t)$ and $\mathfrak D=u\,\mathrm d/\mathrm dt$,
applying $\mathfrak D$ to a probability multiplies it by
$v-t$. The geometric series and its derivatives converge
locally uniformly. Since $\mathfrak D X=-u$, we obtain
\begin{align}
 U_{j+1}&= U_j+\mathfrak D U_j+j u U_{j-1},\notag\\
 V_{j+1}&= V_j+\mathfrak D V_j+(j-1)u V_{j-1}.       \label{eq:abrec}
\end{align}
Here $U_0=U_1=1$, $V_1=2u$ and the last term is absent
for $V_2$. Thus the $U_j$ have nonnegative coefficients,
constant term one and linear coefficient at least one for
$j\ge2$. The recurrence gives
\[
 R_3=2t^2+12t^3+2t^4,\qquad
 R_4=70t^2+220t^3+214t^4+80t^5.
\]
Subtraction in \eqref{eq:abrec} and the product rule give
\begin{equation}\label{eq:rrec}
\begin{split}
 R_{j+1}={}&R_j+\mathfrak D R_j+(j-1)uR_{j-1}\\
       &+2^jt\left(\mathfrak D U_j-t U_j
                        +\frac{3j+1}{2}u U_{j-1}\right).
\end{split}
\end{equation}
For $j\ge2$ the polynomial
$\mathfrak D U_j-t U_j=t((1+t)U'_j-U_j)$ has nonnegative
coefficients. In the parentheses the constant coefficient
is nonnegative by the linear coefficient bound, and the
coefficient at $t^l$, $l\ge1$, is
$(l+1)[t^{l+1}]U_j+(l-1)[t^l]U_j$.
Induction now gives $R_j(t)>0$ for $j\ge3$ and $t>0$
by coefficient positivity. Dividing by $U_k$ proves
\eqref{eq:tilt} for the values $t=1/(p-1)$.

This proves both nonnegativity claims in
\eqref{eq:secondary}. Since $N\ge7$, $r>0$ and
$\gamma>1/2$, we have $c_1>0$, completing the proof
of Theorem~\ref{th:counts}. At $k=2$ the same recurrence
gives $R_2=-4t^2$, and the face integrals used in
\eqref{eq:faceidentity} need no longer converge. For
example, without the empty coordinate, setting one
singleton to zero gives the integral $\int_0^1\dd u/u$.
The sign argument and the expansion both stop before
a second term at this order.

\subsect{A check from the integer part}
For $k\ge3$ equation \eqref{eq:floor} gives the independent
relation
\begin{equation}\label{eq:b1}
              C_1(\sft)=\frac{B_1(\sft)}{d-1}+\gamma B_0(\sft).
\end{equation}
Indeed, for each fixed integer $l\ge1$, partial summation
of the harmonic series gives
\[
  \sum_{h\le x}\frac{\log^l(x/h)}h
     =\frac{L^{l+1}}{l+1}+\gamma L^l+O_l(L^{l-1}).
\]
Insert the first two terms of \eqref{eq:p} in
\eqref{eq:floor}. The remaining terms together cost
$O(L^{d-3/2+\eps})$ for $0<\eps<1/2$, using the trivial
bound on a fixed bounded range of $x/h$. This gives
\eqref{eq:b1}. In \eqref{eq:secondary} the same relation
results from adjoining the empty coordinate. Its own
$D'_S$ vanishes and it contributes an extra harmonic
correction of mass $\gamma$.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
research, proofs, writing, literature searches, code and
internal reviews. The supplement \texttt{ShiftedMoments.lean}
checks the counts of available coordinates and the polynomial
argument in Section~\ref{sec:sign}, including the positivity
of $R_j$ at positive rational arguments for every $j\ge3$.
The script \texttt{local\_factors.py} checks finite examples
of the counts and local factors, and compares the recurrence
with an independent calculation using factorial moments.
The identification of the polynomials with the geometric
moments and the analytic estimates are outside the Lean
verification. The proofs are proposed arguments. No part is
claimed to have been verified and understood by a human.

\end{document}